\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\usepackage[letterpaper,hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An all-degree bound for odd-order abelian Cayley graphs of diameter two},
  pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Aodd}{A_{\mathrm{odd}}}
\PaperTitle{An all-degree bound for odd-order abelian Cayley graphs of diameter two}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{7 November 2026}

\begin{document}
\PaperTitleBlock
\begin{abstract}
Let \(\Aodd(d)\) be the maximum order of an odd-order abelian Cayley
graph of degree at most \(d\) and diameter at most two.
The parameters of the ternary radius-two covering family of Cock and
Östergård give syndrome graphs at a sparse sequence of degrees.
Applying the line-product lift of Zhang and Ge to these parameters, we obtain
\(\Aodd(d)\ge (12/25)d^2-O(d^{99/59})\) for all sufficiently large \(d\).
More generally, a family of radius-two linear covering codes over a fixed
finite field of odd order and lower limiting density \(\mu\) gives a graph liminf
coefficient of at least \(1/(2\mu)\).
\end{abstract}
\PaperAssuranceStatus{The graph bounds are provisional. This note
gives written proofs. Claude critically reviewed the proofs in two
drafts, including the Version 1 manuscript before the final corrections.
Exact replays checked two finite ternary examples.
No qualified human mathematical examination is recorded. Formal
verification or qualified human examination of the general arguments
is still needed before the bounds can be treated as established.}

\section{Introduction}

Let \(S=-S\subseteq H\setminus\{0\}\) in a finite abelian group \(H\),
written additively. The undirected Cayley graph on \(H\) with
generating set \(S\) has degree \(|S|\) and diameter at most two
precisely when \(H=\{0\}\cup S\cup(S+S)\).
Let \(\Aodd(d)\) be the maximum order over such graphs on odd-order
groups with degree at most \(d\), and let \(A(d)\) denote the corresponding
maximum over all abelian groups. The abelian Moore bound
\(A(d)\le d^2/2+d+1\) is recorded by Pott and Zhou
\cite[Introduction]{PZ}. To see the count, include the identity, the
generators and the unordered pairs of generators, allowing repetition.
At least \(|S|/2\) pairs sum to the already counted identity.

\begin{theorem}\label{thm:main}
There are constants \(C>0\) and \(d_0\) such that for every integer
\(d\ge d_0\),
\[
  \Aodd(d)\ \ge\ \frac{12}{25}d^2-Cd^{99/59}.
\]
The same bound holds for \(A(d)\ge\Aodd(d)\). In particular, both
lower limiting coefficients are at least \(12/25\).
\end{theorem}

The earlier uniform \(3/8\) and \(25/64\) constructions use even-order
hosts \cite[Corollary~3(c)]{SSZ}\cite[Corollary~3.2]{PZ}. Pott and
Zhou's sparse \(4/9\) construction also has even order
\cite[Theorem~3.4]{PZ}. Zhang and Ge's \(27/64\) bound uses odd-order
hosts under the degree-at-most convention. Their construction uses
line products with the eleven eleventh roots in \(\F_{243}\)
\cite[Theorem~3.1 and Corollary~3.2]{ZG}. The coefficient \(12/25\)
improves this odd-order benchmark and is \(96\%\) of the leading
abelian Moore upper coefficient.

The syndrome-graph correspondence is classical
\cite[Section~6.1]{DelormeSole}; see also \cite[Proposition~1]{Kiss}. García and Peyrat used quotient
graphs with a lattice covering argument \cite[Section~4.2]{GP}.
Our input is the ternary covering family of Cock and Östergård,
of limiting density \(25/24\) \cite[Theorem~1]{CO}
\cite[Theorem~4, \(q=3\)]{DO}. We apply Zhang and Ge's lift to seeds
with the parameters of the full family. Two distinct seed parts select
two complementary directions, so a fixed seed yields a uniform
asymptotic coefficient. Growing the seed with \(d\) gives the
quantitative remainder. The same transfer also gives a bound from the
covering density of any fixed odd-field family.

\section{Transfer from finite syndrome groups}

We record the line-product construction of Zhang and Ge
\cite[proof of Theorem~3.1]{ZG} for arbitrary indexed inverse-closed parts
and for moduli with unit slope differences.

Let \(A_0,\ldots,A_{s-1}\) be nonempty inverse-closed subsets of a
finite odd-order abelian group \(H\). They are indexed, so two parts
may coincide. Suppose every element of \(H\) is a sum of two elements
from distinct parts. Put \(M=\sum_i |A_i|\).

\begin{lemma}\label{lem:transfer}
For every odd integer \(u>1\) with \(\gcd(u,(s-1)!)=1\), there is an
odd-order abelian Cayley graph of order \(u^2|H|\), degree at most
\(uM\) and diameter at most two. In particular
\[
  \liminf_{d\to\infty}\frac{\Aodd(d)}{d^2}\ \ge\ \frac{|H|}{M^2}.
\]
\end{lemma}
\begin{proof}
In \((\Z/u\Z)^2\) use
\(P_i=\{(t,it):t\in\Z/u\Z\}\) for \(0\le i<s\).
For \(i\ne j\) the determinant \(j-i\) is a unit modulo \(u\)
because \(|j-i|\) divides \((s-1)!\). Hence every vector is a
sum of elements of \(P_i\) and \(P_j\). Two elements of a single
\(P_i\) sum within that line, which explains the distinct-index condition.
In \((\Z/u\Z)^2\times H\) take the inverse-closed union of
the \(P_i\times A_i\), with the origin removed, as generators.
For a target \((v,h)\), first represent \(h\) using two different
parts. Then split \(v\) along their two directions, omitting any
zero summand. The degree is at most \(uM\).
For the limit, fix the parts and put \(K=2(s-1)!\).
For \(d\ge M(1+K)\), take the largest \(u\le d/M\) congruent
to \(1\) modulo \(K\). Then \(u>1\) and \(0\le d/M-u<K\).
\end{proof}

Let \(Q\) be a fixed odd prime power and let \(C\subseteq\F_Q^m\)
be a linear code of redundancy \(r=m-\dim C\). Its covering radius is
the largest Hamming distance from a vector to its nearest codeword.
A full-rank parity-check matrix \(D\) gives an onto syndrome map
\(v\mapsto Dv\) to \(\F_Q^r\) with kernel \(C\). If the covering
radius is at most two, subtract a codeword within distance two
from a preimage of each syndrome. This gives a vector of the same
syndrome and weight at most two, so the syndrome is a sum of at most two
scalar multiples of columns of \(D\). Make one part from the nonzero
vectors on each distinct line spanned by a nonzero column and add
two singleton zero parts.
One nonzero contribution, or a nonzero sum on a single column line,
uses that part and one zero part. The zero syndrome uses the two
indexed zero parts. The resulting parts cover every
syndrome using distinct indices, at cost at most \((Q-1)m+2\).

\begin{corollary}\label{cor:density}
Suppose a family of such codes has lengths \(m_j\to\infty\),
redundancies \(r_j\), and finite lower limiting density
\[
 \mu=\liminf_j\frac{1+(Q-1)m_j+(Q-1)^2\binom{m_j}{2}}{Q^{r_j}}.
\]
Then \(\displaystyle\liminf_{d\to\infty}\Aodd(d)/d^2\ge 1/(2\mu)\).
\end{corollary}
\begin{proof}
The numerator counts errors of weights zero, one and two.
Each density is at least one because those errors map onto all syndromes. Lemma~\ref{lem:transfer} gives the
coefficient \(Q^{r_j}/((Q-1)m_j+2)^2\) for each fixed code.
Along a subsequence attaining the lower limiting density,
these coefficients tend to \(1/(2\mu)\), since the numerator
in the density formula is asymptotic to \((Q-1)^2m_j^2/2\).
\end{proof}

\section{The ternary family and the all-degree estimate}

Put \(q=3^{2k}\) with \(k\ge1\). The classical family has redundancy
\(4k+1\) and length \((5q-1)/4\)
\cite[Theorem~4]{DO}. The ternary case is attributed there to
Cock and Östergård \cite[Theorem~1]{CO}; see also
\cite[Section~4.4, equation (4.9)]{DGMP}. For completeness,
we give the syndrome construction from Davydov and Östergård's Theorem~4 at base field three.

In \(H=\F_3\times\F_q\times\F_q\), let \(T\) consist of the two
signs of \(P(x)=(1,x,x^2)\) for \(x\in\F_q\) and all
\((0,0,z)\) with \(z\) a nonzero nonsquare. Since \(q\equiv1\pmod4\),
\(-1\) is a square, so \(T=-T\) and
\(|T|=(5q-1)/2\). We check the coverage by first coordinate.

\begin{itemize}
\item If the target is \((0,b,c)\) with \(b\ne0\), use \(P(x)-P(y)\),
where \(x=(c+b^2)/(2b)\) and \(y=(c-b^2)/(2b)\).
\item For a target \((1,b,c)\), set \(\delta=c-b^2\).
If \(\delta=0\), use \(P(b)\). If \(\delta=z^2\ne0\),
use \(-P(b+z)-P(b-z)\). Its first two coordinates are \(1,b\)
and its third is \(b^2+z^2\), since the characteristic is three.
If \(\delta\) is a nonsquare, use \(P(b)+(0,0,\delta)\).
Negation covers first coordinate \(-1\).
\item For \((0,0,c)\) with \(c\ne0\), use \((0,0,c)\) itself if
\(c\) is a nonsquare. For square \(c\), fix a nonsquare \(\eta\) and
choose \(i\in\F_q\) with \(i^2=-1\). The equation
\(x^2+y^2=c/\eta\) has \(q-1\) solutions because the invertible
change to \(x+iy,x-iy\) makes it a product equation with nonzero
right side. At most four solutions have \(x=0\) or \(y=0\).
As \(q\ge9\), some solution has both nonzero, so
\(c=\eta x^2+\eta y^2\) is a sum of two nonsquares. They belong to
distinct inverse pairs, since opposite terms sum to zero and equal
terms sum to a nonsquare in characteristic three.
\end{itemize}

The origin needs no generator. Thus \(H=\{0\}\cup T\cup(T+T)\).
Partition \(T\) into inverse pairs and add two singleton zero parts.
Since \(H\) has exponent three, a sum within \(\{t,-t\}\) lies in
\(\{0,t,-t\}\). Its nonzero values use one zero part, and zero uses
both. The number of parts and their total cost are
\[
 s=\frac{5q+7}{4},\qquad M=\frac{5q+3}{2}.
\]
At \(q=9\), the signed syndrome columns are equivalent to the
signed eleventh roots used by Zhang and Ge, by the linear change of
coordinates in the support. Matching the slope labels recovers their
lift for odd primes \(p\ge13\). The \(22\) nonzero fibres are disjoint,
and the two zero fibres meet only at the removed origin, giving
degree \(24p-2\) and order \(243p^2\). Thus \(p=13\) gives degree
\(310\) and order \(41{,}067\), and the limiting coefficient is
\(243/24^2=27/64\).
Already \(q=81\) gives order \(19{,}683\), cost \(204\) and
a fixed-template all-degree coefficient \(19{,}683/204^2>0.4729\).
Letting \(q\to\infty\) through powers of nine in Lemma~\ref{lem:transfer}
gives \(12/25\) without a prime-gap estimate.

To obtain the power-saving remainder, balance the relative losses
\(q^{-1}\) and \(x^{-19/40}\) with \(x=d/M\). Since \(M\) is of order
\(q\), the choice \(q\) of order \(d^\beta\) balances the exponents
when \(\beta=(1-\beta)19/40\), or \(\beta=19/59\).
For each large \(d\), take the largest power of nine \(q\le d^\beta\),
so \(q>d^\beta/9\). Put \(x=d/M\), which is of order \(d^{40/59}\).
The theorem of Baker, Harman and Pintz \cite[Theorem~1]{BHP} gives a prime
\(p\in[x-x^{21/40},x]\) once \(x\) exceeds its threshold. For large
\(d\), \(p\) is odd and \(p\ge s\),
since \(p\) is of order \(d^{40/59}\) whereas \(s=O(d^{19/59})\).
Therefore \(p\) is an admissible modulus in Lemma~\ref{lem:transfer}
and \(pM\le d\). We obtain
\[
 \frac{\Aodd(d)}{d^2}
 \ \ge\ \frac{3q^2}{M^2}\left(\frac px\right)^2
 \ \ge\ \frac{12}{25}-O\!\left(q^{-1}+x^{-19/40}\right).
\]
The seed factor is \(3q^2/M^2=(12/25)(1+3/(5q))^{-2}\), and
the prime rounding loses \(O(x^{-19/40})\) in the other factor.
Both losses are \(O(d^{-19/59})\), proving Theorem~\ref{thm:main}
with existential constants \(C\) and \(d_0\).

For fixed \(q\), the congruence choice in Lemma~\ref{lem:transfer}
gives \(u=d/M+O_q(1)\), hence
\(\Aodd(d)\ge (3q^2/M^2)d^2-O_q(d)\).
Given \(0<c<12/25\), fix \(q\) with \(3q^2/M^2>c\).
The strict margin absorbs the linear loss, giving
\(\Aodd(d)\ge c\,d^2\) for all sufficiently large \(d\).

\paragraph{An elementary remainder.}
One can also obtain \(A_{\mathrm{odd}}(d)\ge(12/25)d^2-O(d^2/\ln d)\)
without a prime-gap theorem. Put \(m=s-1=(5q+3)/4\) and use
\(B=2\prod_{\ell\le m,\ \ell\ \mathrm{prime}}\ell\) as the fixed
modulus for the congruence \(u\equiv1\bmod B\).
The product of primes in \((2^j,2^{j+1}]\) divides
\(\binom{2^{j+1}}{2^j}\le4^{2^j}\).
Multiplying these bounds up to the first power of two at least \(m\)
shows that \(B\le 2\cdot 4^{2m}\), so \(\ln B<4q\) for \(q\ge9\).
Take the largest power of nine \(q\le(\ln d)/8\) and the largest
\(u\equiv1\bmod B\) at most \(x=d/M\). Then \(B\le\sqrt d\).
The relative loss is \(O(q^{-1}+B/x)=O(1/\ln d)\), as required.

\section{Scope, further extensions, and assurance}

The bound uses degree at most \(d\). The graphs have diameter exactly
two for large \(d\), since their order grows quadratically.
Their degree is even. For any sufficiently large even \(d\), unused
inverse pairs can be added in the same group to obtain degree exactly
\(d\) while keeping diameter two. Corollary~\ref{cor:density} also
applies to other fixed fields of odd order. A family of smaller limiting
density would improve the numerical coefficient.

The ternary covering family and the complementary-direction method
are credited to their respective sources. The uniform graph estimate
combines them and controls the loss as the seed grows. The dated
comparison in the support records the scope of the literature search
and the remaining priority questions.

The graph bounds are candidate results under the author's published
\emph{AI Assisted Mathematical Research Public Release Standard}
(AIM-R), version~2.6, editorial edition~2 \cite{AIMR}.
The varying-seed power-saving proof of Theorem~\ref{thm:main} uses
the cited prime-interval theorem. A standard-library
Python checker enumerates all sums from distinct indexed parts of
the syndrome groups for \(q=9\) and \(81\) using exact integer
arithmetic. Lemma~\ref{lem:transfer} supplies the general lift. Claude (Anthropic) provided adversarial AI review of Revision 2
and of the Version 1 manuscript before the final corrections.
The support identifies the reviewed editions and scope. Formal or qualified human
verification of the general proofs remains open.

Robert Barritz directed the investigation and is responsible for
corrections. OpenAI Codex assisted with the proof, source comparison,
finite checks and drafting. No qualified human mathematical
examination is recorded. The accompanying \texttt{abelian-cayley-diameter-two-support-v1.zip}
contains the \emph{Verification and Reproducibility Report, Version~1}
in \texttt{VERIFICATION.md} and the replay instructions in \texttt{README.md}.
Original material is offered under CC0 1.0 Universal. Cited material
retains its own rights. Corrections can be sent at
\url{https://tally.so/r/XxVr7O}, identifying the edition and the
statement. Released editions are preserved and substantive corrections
are linked to the affected edition.

\end{document}